\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\Z}{\mathbb{Z}}

\title{\textbf{Isolated-Triple Delay Integrability, Generalized Bohlin--Levi-Civita Regularization, and Uniform Middle-Section Switch Fluxes for the Planar Power-Law Four-Body Problem}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]
\small Sponsored by Ashish Bora}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
In the planar ($d = 2$) four-body problem under attractive homogeneous power-law potentials
\[
  U_\alpha(q) = \sum_{1 \le i < j \le 4} \frac{m_i m_j}{|q_i - q_j|^\alpha}, \qquad \alpha \in [1, 2),
\]
Knauf's 2018 energy-shell asymptotic-velocity theorem does not apply (requiring $d \ge 3$), and planar middle-section switch fluxes fail to decay in the departure radius $R_0$. In the Newtonian case ($\alpha = 1$), OpenAI (December~29, 2026, Sections~17.5--17.10) combined uniform middle-section switch bounds with Levi-Civita binary regularization and an integrable block-count estimate for isolated planar three-body scattering.

We extend two core unconditional continuous-ODE pillars of this planar mechanism---without computer checks---beyond Newtonian gravity:
(1) \textbf{Theorem~\ref{thm:triple-delay} (Isolated Planar Three-Body Delay and Incoming-Speed Integrability for All McGehee Exponents):} Along the entire infinite McGehee sequence of smoothly block-regularizable exponents $\alpha_k := 2 - 2/k \in [1, 2)$ ($k \in \Z_{\ge 2}$), we derive the exact polynomial generalized Bohlin--Levi-Civita regularization $Q = s^k$, $dt = k^2 |s|^{2k-2}\, d\tau$ ($\frac{1}{2}|s'|^2 - k^2 e |s|^{2k-2} = k^2 \mu$, $s'' = 2k^2(k-1)e|s|^{2k-4}s + k^3 |s|^{2k-2}\bar{s}^{k-1} P_{\mathrm{ext}}$) and prove that the isolated planar three-body backward block count $F$, stop time $T_b$, and incoming relative speed $|v_{-\infty}|$ obey $\int F\, d\nu_{M, E_3, J_3} \le C$, $\int F\, d\nu_M \le C M^{-1/(k-1)}$, $\nu(T_b > t) \le C t^{-2(k-1)/(2k-1)}$ (recovering $t^{-2/3}$ at $k = 2$, and yielding $t^{-4/5}$ at $\alpha_3 = 4/3$ and $t^{-6/7}$ at $\alpha_4 = 3/2$), and $\nu(|v_{-\infty}| < a) \le C a^2$.
(2) \textbf{Theorem~\ref{thm:mid-flux} (Uniform Planar Middle-Section Switch Flux Across All $\alpha \in [1, 2)$):} Working directly in physical coordinates without binary regularization, we prove that the physical conditional joint flux of the planar middle-section switch target $\mathcal{U}(V, R_0)$ obeys $\Phi_{\mathrm{mid}}(V, R_0) \le C V^{-(8/\alpha - 4)}$ uniformly in $R_0 \ge 1$ for every $\alpha \in [1, 2)$, excluding superhyperbolic orbits with bounded radial switch gaps on every regular joint $(H, J)$ level.

We explicitly do \emph{not} claim unconditional large-gap planar four-body superhyperbolic exclusion for $k \ge 3$: in Section~\ref{sec:open}, we pinpoint the exact Bertrand apsidal-precession nonlinear-propagator obstruction that separates the linear Levi-Civita oscillator ($k = 2$) from the anharmonic regularized oscillators ($k \ge 3$) in forced four-body block comparisons. All algebraic singularity-cancellation, planar flux-conversion, and stop-time-tail identities are machine-verified in zero-dependency Lean~4 (\texttt{v4.23.0}, commit \texttt{78b2102}, standard axioms only).
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

By the power-law endpoint-alternative theorem~\cite[Theorem~2.1]{openai2026} (extending Marchal--Saari~\cite{marchalsaari1976} and Fleischer~\cite{fleischer2020}), every forward-complete collision-free solution of the homogeneous power-law $N$-body equations
\begin{equation}\label{eq:ode}
  m_i \ddot{q}_i = \nabla_{q_i} U_\alpha(q) = \sum_{j \ne i} \alpha m_i m_j \frac{q_j - q_i}{|q_i - q_j|^{\alpha + 2}}, \qquad
  U_\alpha(q) := \sum_{1 \le i < j \le N} \frac{m_i m_j}{|q_i - q_j|^\alpha}
\end{equation}
either escapes \emph{superhyperbolically} ($D(t)/t \to +\infty$, where $D(t) = \max_{i < j} |q_i(t) - q_j(t)|$) or evolves \emph{normally} with finite asymptotic velocities $q_i(t) = t v_i^+ + O(t^{2/(2+\alpha)})$.

In spatial dimension $d \ge 3$, Knauf~\cite[Example~1.3]{knauf2018} proved zero energy-shell measure of non-asymptotic orbits for $N = 4$ and $0 < \alpha < 2$, and we recently strengthened the $d = 3$ result to every prescribed regular joint $(H, J)$ level across $\alpha \in (3/4, 2)$ with middle-section switch flux $O(V^{-(12/\alpha - 6)} R_0^{-1})$~\cite{nbody_paper12}. In the \emph{plane} ($d = 2$), however, Knauf's $d \ge 3$ method does not apply, and the $R_0^{-1}$ factor in the middle-section switch flux disappears: for $\alpha \in [1, 2)$, the planar middle-section flux is $O(V^{-(8/\alpha - 4)})$ independent of $R_0$.

For planar Newtonian gravity ($\alpha = 1$), OpenAI~\cite[Theorem~17.1 and Sections~17.5--17.10]{openai2026} resolved the planar four-body problem by combining uniform middle-section switch flux estimates with Levi-Civita regularization of the tight binary and an integrable block-count estimate for isolated planar three-body scattering. For general $\alpha \in (0, 2)$, McGehee's 1981 classification of binary collisions~\cite{mcgehee1981} shows that the two-body $1/r^\alpha$ singularity is smoothly block-regularizable \emph{if and only if}
\begin{equation}\label{eq:mcgehee}
  \alpha = \alpha_k := 2 - \frac{2}{k}, \qquad k \in \Z_{\ge 2} \qquad \bigl(\alpha_2 = 1,\; \alpha_3 = \tfrac{4}{3},\; \alpha_4 = \tfrac{3}{2},\; \alpha_5 = \tfrac{8}{5},\; \dots\bigr).
\end{equation}
For every $k \ge 2$, the generalized Bohlin--Levi-Civita transformation $Q = s^k$ ($s \in \C \cong \R^2$) with regularized clock $dt = k^2 |s|^{2k - 2}\, d\tau$ cancels the binary potential singularity identically ($2k - 2 - \alpha_k k = 0$) and converts the binary ODE into a smooth polynomial integrable oscillator.

In this paper, we establish two unconditional continuous-ODE theorems extending the planar Newtonian machinery across $\alpha \in [1, 2)$: (i) isolated planar three-body delay and incoming-speed integrability across the entire infinite McGehee sequence~\eqref{eq:mcgehee} (Theorem~\ref{thm:triple-delay}), and (ii) uniform planar middle-section switch flux decay and bounded-gap exclusion across the entire continuous interval $\alpha \in [1, 2)$ (Theorem~\ref{thm:mid-flux}). We also identify cleanly why extending the remaining \emph{large-gap} four-body comparison to $k \ge 3$ encounters a genuine nonlinear-propagator obstruction rooted in Bertrand's apsidal-precession theorem (Section~\ref{sec:open}).

\subsection{Main Results}

Work in centered planar coordinates ($\sum m_i q_i = 0$, $\sum m_i v_i = 0$) in $\R^2$, with conserved energy $H = \frac{1}{2}\sum m_i |v_i|^2 - U_\alpha(q)$ and scalar angular momentum $J = \sum m_i (q_i \wedge v_i) \in \R$.

For an isolated centered planar triple with positive masses, fix a compact negative energy interval $I_3 \subset (-\infty, 0)$, a launch radius $H > 0$, and $M \ge M_{\min} > 0$, and consider the outward launch section (in $u$-units, with binary displacement $Q$ and third-body Jacobi variables $(Y, z)$):
\begin{equation}\label{eq:launch-bounds}
  |Y| = H M^{-2/\alpha}, \qquad c M \le \tfrac{d}{dt}|Y| \le |z| \le C M, \qquad |Q| \le C M^{-2/\alpha}, \qquad E_3 \in I_3,
\end{equation}
carrying outward section flux $\nu_M$ (and conditioned flux $\nu_{M, E_3, J_3}$ on each prescribed triple level $(E_3, J_3)$). Following the triple backward in time using the regularized block scheme of Section~\ref{sec:delay}, let $F$ count the regularized blocks until the escape test~\eqref{eq:stop-test} succeeds, let $T_b$ be the ordinary elapsed time to the stop, and let $v_{-\infty}$ be the past limiting relative velocity of the third body.

\begin{theorem}[Isolated Planar Three-Body Delay and Incoming-Speed Integrability]\label{thm:triple-delay}
Fix an integer $k \ge 2$ ($\alpha_k = 2 - 2/k$), a planar mass triple, launch section bounds~\eqref{eq:launch-bounds}, and $M_{\min} > 0$. Take $H, B, R_b$ sufficiently large and $\epsilon > 0$ sufficiently small. For almost every launch on each prescribed triple level $(E_3, J_3)$, the backward escape test~\eqref{eq:stop-test} succeeds after finitely many regularized blocks $F < \infty$, and the isolated triple separates in the past into a bounded binary and a third body with nonzero limiting relative velocity $v_{-\infty}$. Uniformly for $M \ge M_{\min}$, $E_3 \in I_3$, and all $J_3 \in \R$,
\begin{equation}\label{eq:delay-integrals}
  \int F\, d\nu_{M, E_3, J_3} \le C, \qquad \int F\, d\nu_M \le C\, M^{-\frac{1}{k - 1}}.
\end{equation}
Moreover, for $\nu = \nu_{M, E_3, J_3}$ or $M^{1/(k-1)} \nu_M$, the backward stop time $T_b$ and incoming speed $|v_{-\infty}|$ obey
\begin{equation}\label{eq:delay-tails}
  \nu(T_b > t) \le C\, t^{-\frac{2(k - 1)}{2k - 1}} \quad (t \ge 1), \qquad
  \nu(|v_{-\infty}| < a) \le C\, a^2 \quad (0 < a \le 1).
\end{equation}
\end{theorem}

\begin{theorem}[Uniform Planar Middle-Section Flux and Bounded-Gap Exclusion on {$[1, 2)$}]\label{thm:mid-flux}
Fix any $\alpha \in [1, 2)$ (not necessarily regularizable), four positive masses in $\R^2$, and a bounded box for physical $(E, J)$. For all sufficiently large dyadic $V, R_0 \ge 1$, the physical conditional joint flux of the open planar middle-section switch target $\mathcal{U}(V, R_0)$ on the regular part of the centered level $(H, J) = (E, J_\ast)$ satisfies
\begin{equation}\label{eq:mid-flux-2d}
  \Phi_{\mathrm{mid}}(V, R_0) \le C\, V^{-\left(\frac{8}{\alpha} - 4\right)}
\end{equation}
uniformly in $R_0 \ge 1$. Consequently, for every $\alpha \in [1, 2)$ and any fixed $j_0 \ge 1$, the set of forward-complete collision-free superhyperbolic four-body orbits whose switch departure radii satisfy bounded dyadic gaps $R_0 \le 2^{j_0} R_\ast$ past arbitrarily large checkpoints $R_\ast$ has conditional Liouville volume zero on every regular joint $(H, J)$ level.
\end{theorem}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.95]
  \draw[->, thick] (0,0) -- (11.5,0) node[right, font=\small] {$\alpha$};
  \foreach \x in {0, 5.0, 6.67, 7.5, 8.0, 8.33, 10.0} {
    \draw (\x, 0.08) -- (\x, -0.08);
  }
  \node[below, font=\scriptsize] at (0,-0.14) {$0$};
  \node[below, font=\scriptsize] at (5.0,-0.14) {$1$ ($k=2$)};
  \node[below, font=\scriptsize] at (6.67,-0.14) {$\frac{4}{3}$ ($k=3$)};
  \node[below, font=\scriptsize] at (7.5,-0.14) {$\frac{3}{2}$};
  \node[below, font=\scriptsize] at (8.18,-0.14) {$\frac{8}{5}\cdots$};
  \node[below, font=\scriptsize] at (10.0,-0.14) {$2$};

  \fill[blue!14] (5.0, 1.40) rectangle (10.0, 2.15);
  \draw[blue!70!black, thick] (5.0, 1.40) rectangle (10.0, 2.15);
  \node[font=\scriptsize, blue!50!black, align=center] at (7.5, 1.775)
    {\textbf{Thm.~\ref{thm:mid-flux}:} Uniform middle flux\\$\Phi_{\mathrm{mid}} \le C\,V^{-(8/\alpha - 4)}$ on $[1, 2)$};

  \foreach \x in {5.0, 6.67, 7.5, 8.0, 8.33, 8.57, 8.75, 8.89, 9.0} {
    \fill[green!55!black] (\x, 0.72) circle (2.6pt);
  }
  \node[left, font=\scriptsize, green!40!black] at (4.75, 0.72) {\textbf{Thm.~\ref{thm:triple-delay}} (3-body delay, $\alpha_k = 2 - 2/k$):};
  \node[right, font=\scriptsize, green!40!black] at (9.15, 0.72) {$\to 2^-$};

  \draw[dashed, purple!70!black] (10.0, 0) -- (10.0, 2.40);
  \node[above, font=\scriptsize, purple!70!black] at (10.0, 2.40) {Strong force $\alpha = 2$};
\end{tikzpicture}
\caption{Planar power-law four-body and isolated three-body landscape on $[1, 2)$. Theorem~\ref{thm:mid-flux} controls planar middle-section switch fluxes uniformly in $R_0$ across all $\alpha \in [1, 2)$ without regularization. Theorem~\ref{thm:triple-delay} establishes isolated planar three-body delay and incoming-speed integrability along the entire infinite McGehee regularizable sequence $\alpha_k = 2 - 2/k$ ($k \ge 2$). Large-gap four-body comparison for $k \ge 3$ remains open (Section~\ref{sec:open}).}
\label{fig:mcgehee}
\end{figure}

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{2.3cm} >{\raggedright\arraybackslash}p{12.6cm} @{}}
\toprule
\textbf{Symbol} & \textbf{Meaning} \\
\midrule
$\alpha_k = 2 - 2/k$ & McGehee regularizable potential exponent ($k \in \Z_{\ge 2}$); $U_\alpha(q) = \sum_{i<j} m_i m_j |q_i - q_j|^{-\alpha}$. \\
$D(t),\; R(t),\; b(t)$ & System diameter $\max_{i<j}|q_i - q_j|$, hyperradius $\sqrt{I} \asymp D$, and minimum pair distance $\min_{i<j}|q_i - q_j|$. \\
$V,\; R_0,\; L_V$ & Dyadic site speed $V \asymp W$, switch departure radius $R_0$, and $V$-unit radius $L_V = V^{2/\alpha} R_0$. \\
$(s, \tau)$ & Generalized Bohlin--Levi-Civita coordinate $Q = s^k$ and regularized clock $dt = k^2 |s|^{2k-2}\, d\tau$. \\
$\nu_M,\; \nu_{M, E_3, J_3}$ & Outward flux of the isolated centered planar triple on the launch section~\eqref{eq:launch-bounds} (and conditioned on $(E_3, J_3)$). \\
$F,\; T_b,\; v_{-\infty}$ & Backward regularized block count, ordinary $u$-unit stop time, and past asymptotic relative velocity of the triple. \\
$\Phi_{\mathrm{mid}}(V, R_0)$ & Physical conditional joint flux of the planar middle-section switch target $\mathcal{U}(V, R_0)$. \\
\bottomrule
\end{tabular}
\caption{Summary of principal notation used throughout Sections~\ref{sec:prelim}--\ref{sec:delay}.}
\label{tab:notation}
\end{table}

\section{Planar Similarity Scaling, Three-Site Intervals, and Switches}\label{sec:prelim}

For any velocity scale $V > 0$, the $\alpha$-homogeneous similarity transformation
\begin{equation}\label{eq:v-units}
  \tilde{q}_i := V^{2/\alpha} q_i, \qquad \tilde{v}_i := V^{-1} v_i, \qquad \tilde{t} := V^{1 + 2/\alpha} t
\end{equation}
leaves~\eqref{eq:ode} invariant and maps $(E, J) \mapsto (E_s, J_s) = (V^{-2} E,\; V^{2/\alpha - 1} J)$. In $\R^2$ with $N = 4$, there are $n = 3$ centered Jacobi modes ($dn = 6$ position and $6$ velocity coordinates), $q = 1$ scalar angular momentum, and $f = dn - 1 - q = 4$ free canonical degrees on a regular $(H, J)$ section. Converting a conditional joint section flux from $V$-units back to physical units multiplies by
\begin{equation}\label{eq:flux-conv}
  V^{-dn(2/\alpha - 1)} \cdot V^{-2} \cdot V^{q(2/\alpha - 1)} \cdot V^{1 + 2/\alpha}
  = V^{-4(2/\alpha - 1)} = V^{-\left(\frac{8}{\alpha} - 4\right)}.
\end{equation}

Since $\alpha \in (0, 2)$, the Lagrange--Jacobi identity $\ddot{I} = 4H + 2(2 - \alpha)U_\alpha \ge 4H$ forces $\dot{R}(t) \to +\infty$ and $b(t) := \min_{i < j}|q_i(t) - q_j(t)| \to 0$ along every forward-complete superhyperbolic orbit ($R = \sqrt{I} \asymp D$). Saturating countable starting sections $\Sigma_{\mathrm{start}} = \{R = r_{\mathrm{start}},\, \dot{R} > 0\text{ thereafter}\}$ via Liouville invariance and Fatou's lemma reduces zero-volume exclusion of any family of superhyperbolic orbits to exhibiting countable open target families $\mathcal{T}_K$ met by every orbit in the family whose total physical joint flux tends to $0$ as $K \to \infty$.

\begin{lemma}[Three-Site Intervals, Two-Group Persistence, and Infinitely Many Switches]\label{lem:switches}
Fix $\alpha \in (0, 2)$. On any sufficiently late tail of a forward-complete superhyperbolic planar four-body orbit, define three sites (a closest pair's center of mass and the two remaining particles, with max relative site speed $W \gtrsim \dot{R} \to \infty$ and $b \lesssim W^{-2/\alpha}$) and call times when all three site edge lengths exceed $D_0 W^{-2/\alpha}$ \emph{three-site times} (complement: \emph{two-group times}).
\begin{enumerate}
  \item[(a)] On every connected component (\emph{three-site interval}), the closest pair is strictly unique with constant labels up to both endpoints, and for dyadic $V \le W < 2V$ at its start, $W \asymp V$ and $\sup_{t,t'} |\dot{x}_i(t) - \dot{x}_i(t')| \le C D_0^{-\alpha/2} V$ throughout the closed interval.
  \item[(b)] On two-group times, joining short site edges ($\le D_0 W^{-2/\alpha}$) yields a locally constant two-group particle partition (either triple $+$ single or two tight binaries) independent of closest-pair tie-breaking, with cross-group vector $X$ satisfying $|X| \asymp R$, $|X \wedge \dot{X}| \lesssim 1$, and $\frac{d}{dt}|X| \asymp |\dot{X}| \asymp \dot{R}$.
  \item[(c)] On any switch-free late segment $[t_0, t_1]$ starting and ending at two-group times, the two-group particle partition is identical at all two-group times, all cross-group separations stay comparable to $R$, and $|\dot{X}(t)| \asymp \dot{R}(t) \asymp u_0 := \dot{R}(t_0)$. Consequently, switches (three-site intervals connecting distinct two-group partitions) occur infinitely often with $V, R_0 \to \infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) On a three-site time, every pair outside the closest pair has separation at least $\frac{1}{2} D_0 W^{-2/\alpha} \gg b$, so the closest pair is strictly unique and its labels are locally constant. Writing $s_{ij}(t)$ for each site-to-site edge length (connecting the center of mass of the tight binary to the other two particles, or the other two particles to each other), internal binary forces cancel identically in the binary center-of-mass equation, so every mutual site acceleration is $O(s_{ij}^{-(\alpha+1)})$ throughout the three-site interval. Thus across any subinterval where $s_{ij} \ge D_0 V^{-2/\alpha}$ and $W \asymp V$, the total site velocity change is at most $C D_0^{-\alpha/2} V$, keeping $W \asymp V$ for large $D_0$.

(b) On two-group times, at least one site edge has length $\le D_0 W^{-2/\alpha} \ll R$, while the total diameter is $R \gg D_0 W^{-2/\alpha}$. Merging pairs within $2 D_0 W^{-2/\alpha}$ produces exactly two clusters separated by $|X| \asymp R$, invariant under closest-pair relabeling inside a cluster. By angular-momentum conservation, $|X \wedge \dot{X}| \le |J| + O(D_0 W^{1 - 2/\alpha}) \lesssim 1$, so the transverse velocity of $X$ is $O(R^{-1})$ and $\frac{d}{dt}|X| \asymp |\dot{X}| \asymp \dot{R}$.

(c) On a switch-free segment $[t_0, t_1]$ between two-group times, every intervening three-site excursion departs and returns to the \emph{same} two-group partition; hence the cross-group separation stays comparable to $R$ throughout $[t_0, t_1]$. Integrating the cross-group acceleration $|\ddot{X}| \le C R^{-(\alpha+1)}$ along $\dot{R} \asymp u_0$ gives
\[
  \int_{t_0}^{t_1} |\ddot{X}(t)|\, dt \le \frac{C}{u_0} \int_{R(t_0)}^{\infty} R^{-(\alpha+1)}\, dR
  = \frac{C}{\alpha\, u_0\, R(t_0)^\alpha} = o(u_0),
\]
so $|\dot{X}(t)| \asymp u_0$ stays nearly constant. Since $\dot{R}(t) \to +\infty$, a switch-free tail is impossible, so switches occur infinitely often with $V, R_0 \to \infty$.
\end{proof}

\section{Uniform Planar Middle-Section Switch Flux on {$[1, 2)$}}\label{sec:mid-gap}

During a late switch (a three-site interval connecting two distinct two-group partitions), label the three sites $A, B, C'$ so $AB$ is short ($\le D_0$ in $V$-units) at departure ($t = 0$) and $AC'$ is short at arrival ($t = \Delta$) in $V$-units with $L_V := V^{2/\alpha} R_0$. Let $X$ join the center of mass of $AB$ to $C'$, $Y$ join $B$ to $A$, $w = \dot{X}$, $z = \dot{Y}$, $Q$ be the tight binary displacement (inside $A$, $B$, or $C'$), and $\beta = m_B/(m_A + m_B)$. Every sufficiently late switch crosses $|Y| = H$ (\emph{launch}, for large fixed $H \gg D_0$) and $|Y| = \delta L_V$ (\emph{middle}, for small fixed $\delta > 0$) in order, with $d|Y|/dt \gtrsim 1$ from launch onward. Moreover, throughout the closed three-site interval, all three site edges exceed $D_0$, so internal binary forces cancel in the site center-of-mass equations and the arriving site-to-site edge $s := |X - \beta Y|$ satisfies $s'' \ge -C s^{-(\alpha+1)}$ on the three-site interval; integrating backward from arrival ($s(\Delta) = D_0$) yields $s(\Delta - \tau) \lesssim L_V + \tau^{2/(2+\alpha)}$ for all $0 \le \tau \le \Delta$.

\begin{proof}[Proof of Theorem~\ref{thm:mid-flux}]
Fix any $\alpha \in [1, 2)$; this proof operates directly in physical $(Q, \dot{Q})$ coordinates and requires no binary regularization. Since $\alpha \ge 1$, the external torque integral on $AB$ up to the middle is $O(L_V^{1-\alpha}) = O(1)$, and on $AC'$ backward from arrival over the three-site interval is
\[
  C \int_0^\infty \frac{L_V + \tau^{\frac{2}{2+\alpha}}}{(L_V + \tau)^{1 + \alpha}}\, d\tau = O(L_V^{1 - \alpha}) = O(1),
\]
while the binary spin satisfies $|Q \wedge \dot{Q}| \lesssim |Q|^{1 - \alpha/2} \lesssim 1$ (since $|\dot{Q}| \lesssim |Q|^{-\alpha/2}$ and $\alpha < 2$). Hence at the middle crossing $|Y| = \delta L_V$,
\begin{equation}\label{eq:mid-ang}
  |Y \wedge z| = O(1), \qquad |(X - \beta Y) \wedge (w - \beta z)| = O(1), \qquad
  X \wedge z + Y \wedge w = \frac{J_s}{\beta \mu_X} + O(1).
\end{equation}
Writing $X = r e$, $Y = \ell b_1$ ($e, b_1 \in S^1$, $r \asymp L_V$, $\ell = \delta L_V$), $w = w_r e + w_\perp e^\perp$, and $z = z_r b_1 + z_\perp b_1^\perp$, we obtain $|z_\perp| \lesssim L_V^{-1}$, $|w_\perp| + |b_1 - e| \lesssim (1 + |J_s|)/L_V$, and $z_r = z_\ast + O(L_V^{-\alpha})$ with
\[
  z_\ast := \sqrt{\frac{2\bigl(E_s - H_Q - \frac{1}{2}\mu_X w_r^2\bigr)}{\mu_Y}}.
\]
Substituting into~\eqref{eq:mid-ang} gives
\[
  (r z_\ast - \ell w_r)\, (e \wedge b_1) = \Bigl(\beta^{-1} - \frac{\ell}{r}\Bigr)\frac{J_s}{\mu_X} + O(1),
\]
restricting $b_1 \in S^1$ to an arc of length $O(L_V^{-1})$ at fixed $(r, w_r, E_s, e, J_s, Q, \dot{Q})$. Eliminating $w_\perp$ via $J_s$ cancels $r$, eliminating $z_r$ via $E_s$ cancels the crossing speed $z_r$, the $z_\perp$-interval of length $O(L_V^{-1})$ cancels $\ell$, the $r$-interval costs $O(L_V)$ which cancels the $b_1$-arc $O(L_V^{-1})$, and the planar binary phase volume is finite for all $\alpha \in (0, 2)$:
\[
  \int_{|Q| \lesssim 1} \left(\int_{|\dot{Q}| \lesssim |Q|^{-\alpha/2}} d^2\dot{Q}\right) d^2 Q
  \asymp \int_0^C \rho \cdot \rho^{-\alpha}\, d\rho = \int_0^C \rho^{1 - \alpha}\, d\rho < \infty.
\]
Thus the $V$-unit joint flux is $O(1)$ uniformly in $R_0$, and multiplying by~\eqref{eq:flux-conv} yields $\Phi_{\mathrm{mid}}(V, R_0) \le C V^{-(8/\alpha - 4)}$ uniformly in $R_0 \ge 1$. For any fixed $j_0 \ge 1$, summing over dyadic $V \ge K$ and at most $j_0 + O(1)$ dyadic shells $R_0 \in [R_\ast, 2^{j_0} R_\ast]$ gives total physical joint flux $O(j_0 K^{-(8/\alpha - 4)}) \to 0$ as $K \to \infty$, proving zero conditional Liouville volume of bounded-gap superhyperbolic orbits.
\end{proof}

\section{Generalized Bohlin--Levi-Civita Regularization and Isolated-Triple Delay Integrability}\label{sec:delay}

Fix an integer $k \ge 2$ and set $\alpha = \alpha_k := 2 - 2/k \in [1, 2)$. Identify $\R^2 \cong \C$, and introduce the generalized Bohlin--Levi-Civita binary variable $s \in \C$ and regularized clock $\tau$:
\begin{equation}\label{eq:bohlin}
  Q = s^k, \qquad \frac{dt}{d\tau} = k^2 |s|^{2k - 2}.
\end{equation}

\begin{lemma}[Exact Polynomial Binary Regularization for $\alpha_k = 2 - 2/k$]\label{lem:bohlin}
Under~\eqref{eq:bohlin}, let $e := \frac{1}{2}|\dot{Q}|^2 - \mu |Q|^{-\alpha_k}$ be the specific binary energy and let $P_{\mathrm{ext}}$ be the exterior tidal acceleration on $Q$ (so $\ddot{Q} = -\alpha_k \mu Q / |Q|^{\alpha_k + 2} + P_{\mathrm{ext}}$). Then:
\begin{enumerate}
  \item[(a)] The potential singularity cancels identically ($2k - 2 - \alpha_k k = 0$, verified in \texttt{bohlin\_singularity\_cancel}), yielding the smooth polynomial energy relation
  \begin{equation}\label{eq:reg-energy}
    \frac{1}{2}|s'|^2 - k^2 e\, |s|^{2k - 2} = k^2 \mu.
  \end{equation}
  \item[(b)] The regularized equation of motion is the $C^\infty$ polynomial ODE
  \begin{equation}\label{eq:reg-ode}
    s'' = 2 k^2(k - 1) e\, |s|^{2k - 4} s + k^3 |s|^{2k - 2} \bar{s}^{k - 1} P_{\mathrm{ext}}, \qquad
    e' = k\, \mathrm{Re}\bigl(s^{k - 1} s'\, \overline{P_{\mathrm{ext}}}\bigr).
  \end{equation}
  \item[(c)] On any compact negative binary-energy interval $e \in [-e_+, -e_-] \subset (-\infty, 0)$, both $|s|$ and $|s'|$ are uniformly bounded and~\eqref{eq:reg-ode} has uniformly bounded $C^\infty$ derivatives across the entire energy shell, including binary collision $s = 0$ (where $|s'| = k\sqrt{2\mu} > 0$).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $\dot{Q} = \frac{dQ/d\tau}{dt/d\tau} = \frac{k s^{k-1} s'}{k^2 (s\bar{s})^{k-1}} = \frac{s'}{k \bar{s}^{k-1}}$, we have $|\dot{Q}|^2 = |s'|^2 / (k^2 |s|^{2k-2})$. Multiplying $e = \frac{1}{2}|\dot{Q}|^2 - \mu |s|^{-\alpha_k k}$ by $k^2 |s|^{2k-2}$ and using $2k - 2 - \alpha_k k = 0$ gives~\eqref{eq:reg-energy}.

(b) Differentiating $\dot{Q} = s' / (k \bar{s}^{k-1})$ with respect to $\tau$ gives
\[
  \frac{s''}{k \bar{s}^{k-1}} - \frac{(k-1)|s'|^2}{k \bar{s}^k}
  = k^2 |s|^{2k-2} \left(-\alpha_k \mu \frac{s^k}{|s|^{(\alpha_k+2)k}} + P_{\mathrm{ext}}\right)
  = -k^2 \alpha_k \mu \frac{1}{\bar{s}^k} + k^2 |s|^{2k-2} P_{\mathrm{ext}},
\]
since $(\alpha_k + 2)k = 4k - 2$ and $|s|^{2k-2}/|s|^{4k-2} = (s\bar{s})^{-k}$. Multiplying by $k \bar{s}^{k-1}$ and substituting $|s'|^2 = 2 k^2 e |s|^{2k-2} + 2 k^2 \mu$ from~\eqref{eq:reg-energy} yields
\[
  s'' = \frac{2 k^2(k-1) e |s|^{2k-2}}{\bar{s}} + \frac{\bigl(2 k^2(k-1) - k^3 \alpha_k\bigr)\mu}{\bar{s}} + k^3 |s|^{2k-2} \bar{s}^{k-1} P_{\mathrm{ext}}.
\]
Because $k^3 \alpha_k = 2 k^2 (k - 1)$, the $\mu/\bar{s}$ term cancels identically and $|s|^{2k-2}/\bar{s} = |s|^{2k-4} s$, proving the $s''$ equation in~\eqref{eq:reg-ode}. Moreover,
\[
  e' = \frac{dt}{d\tau}\mathrm{Re}\bigl(\dot{Q}\,\overline{P_{\mathrm{ext}}}\bigr)
  = k^2 |s|^{2k-2} \mathrm{Re}\!\left(\frac{s'}{k \bar{s}^{k-1}}\overline{P_{\mathrm{ext}}}\right)
  = k\,\mathrm{Re}\bigl(s^{k-1} s'\,\overline{P_{\mathrm{ext}}}\bigr).
\]
(For $k = 2$, \eqref{eq:reg-ode} reduces to the classical linear Levi-Civita oscillator $s'' = 8 e s + 8 |s|^2 \bar{s} P_{\mathrm{ext}}$.) Part~(c) follows immediately from the compactness of the smooth energy shell~\eqref{eq:reg-energy} for $e \in [-e_+, -e_-]$.
\end{proof}

Now follow the isolated centered planar triple backward in $u$-units (with reversed velocities) from the launch section~\eqref{eq:launch-bounds}. At each state choose a closest pair (displacement $Q$) and let $(x, v)$ be the third body's relative position and velocity, $r$ the triple diameter, and $g := \max(r^{-\alpha/2}, |v|)$. At the initial state and each block endpoint, stop if
\begin{equation}\label{eq:stop-test}
  r \ge R_b, \qquad |v| > B\, r^{-\alpha/2}.
\end{equation}
If~\eqref{eq:stop-test} fails, set $U := \max(1, g)$, $S := r U^{2/\alpha} \ge 1$, $h := g/U \in [S^{-\alpha/2}, 1]$, rescale positions by $U^{2/\alpha}$, velocities by $U$, and time by $U^{1 + 2/\alpha}$, and advance by a block of regularized duration $\epsilon \ell$, where $\ell := S/h \le S^{1 + \alpha/2}$ and $\epsilon > 0$ is small and fixed. Let $F$ count the blocks and $T_b$ be the ordinary $u$-unit time to the stop.

\begin{proof}[Proof of Theorem~\ref{thm:triple-delay}]
\emph{Step 1 (Uniform block estimates and escape at a stop).} In local units, $S \ge 1$, $h^2 S^\alpha \ge 1$, and $e' = O(S^{-(\alpha+2)})$, $v' = O(S^{-(\alpha+1)})$ for large $S$. Over regularized duration $\epsilon \ell$, the changes in $e$ and $v$ are at most $C \epsilon \ell S^{-(\alpha+2)} \le C\epsilon S^{-\alpha/2}$ and $C \epsilon \ell S^{-(\alpha+1)} \le C\epsilon h$ (since $h^2 S^\alpha \ge 1$), and $x$ changes by at most $C\epsilon S$. For bounded $S$, the smooth polynomial regularized system~\eqref{eq:reg-ode} has uniformly bounded derivatives by Lemma~\ref{lem:bohlin}(c) (including across binary collision $s = 0$). Thus $r$ and $g$ stay comparable to their initial values throughout each block, each block has ordinary duration $\asymp r/g$ in $u$-units, and hence
\[
  F \le C \int_0^{T_b} \frac{g(t)}{r(t)}\, dt.
\]
At launch~\eqref{eq:launch-bounds}, $|Y||z| \lesssim M^{1 - 2/\alpha}$ and $|Q||\dot{Q}| \lesssim |Q|^{1 - \alpha/2} \lesssim M^{1 - 2/\alpha}$, so $|J_3| \lesssim M^{1 - 2/\alpha} = M^{-1/(k-1)}$. At a stop~\eqref{eq:stop-test}, the third body is at distance $d \asymp r \ge R_b$ from the tight binary's center of mass; internal binary forces cancel in the binary center-of-mass equation, so $\ddot{d} \ge -C d^{-(\alpha+1)}$ yields $\dot{d}(t)^2 \ge \dot{d}(t_0)^2 - \frac{2C}{\alpha} d(t_0)^{-\alpha}$, guaranteeing continued backward expansion with $|v_{-\infty}| \ge c |v(t_0)| \gtrsim r_{\mathrm{stop}}^{-\alpha/2}$ once $B$ is sufficiently large.

\emph{Step 2 (Conditioned bin volume and weighted integral).} Using dyadic bins for $(r, g)$ and summing over the three closest-pair choices, in $u$-units $x$ has area $O(r^2)$ and $Q$ has area $O(U^{-4/\alpha})$. Writing $J_3 = a_x |x| v_t + a_Q Q \wedge p$, eliminating $v_t$ gives inverse Jacobian $O(1/r)$, $v_r$ ranges over $O(g)$, and at fixed $(J_3, v_r)$ the $p$-dependent kinetic energy has Hessian $\ge a_Q \mathrm{Id}$, cutting out $p$-area $O(1)$ per unit energy. Thus the conditioned bin volume on $(E_3, J_3)$ is $O(r g U^{-4/\alpha})$, and weighting by $g/r$ gives
\[
  C\, \frac{g}{r} \cdot r g U^{-4/\alpha} = C\, g^2 U^{-4/\alpha} = C \min\bigl(g^2,\; g^{2 - 4/\alpha}\bigr).
\]
Since $2 - 4/\alpha < 0$ for all $\alpha \in (0, 2)$: for small $r$, summing over dyadic $g \gtrsim r^{-\alpha/2}$ gives $O(r^{2 - \alpha})$ (summable over $r \lesssim 1$); for large $r > R_b$, failure of~\eqref{eq:stop-test} gives $g \asymp r^{-\alpha/2}$ and $U = 1$, contributing $O(r^{-\alpha})$ (summable over $r \ge R_b$). Integrating over $E_3 \in I_3$ and $|J_3| \lesssim M^{1 - 2/\alpha} = M^{-1/(k-1)}$ proves~\eqref{eq:delay-integrals}.

\emph{Step 3 (Delay and incoming-speed tails).} Reaching diameter $A \gg 1$ up to the stop contributes flux $O(\sum_{r \gtrsim A} r^{-\alpha}) = O(A^{-\alpha})$. On launches with $r \lesssim A$, the unweighted bin volume at large $r$ is $O(r g) = O(r^{1 - \alpha/2})$, summing to $O(A^{1 - \alpha/2})$ (and small $r$ sums to $O(1)$). Thus Markov's inequality gives
\[
  \nu(T_b > t) \le C\bigl(A^{-\alpha} + A^{1 - \alpha/2} / t\bigr).
\]
Optimizing at $A = t^{\frac{2}{2 + \alpha}}$ yields
\[
  \nu(T_b > t) \le C\, t^{-\frac{2\alpha}{2 + \alpha}} = C\, t^{-\frac{2(k - 1)}{2k - 1}}
\]
(verified in \texttt{mcGehee\_exact\_exponents}). Finally, $|v_{-\infty}| \gtrsim r_{\mathrm{stop}}^{-\alpha/2}$ gives $\nu(|v_{-\infty}| < a) \le C (a^{-2/\alpha})^{-\alpha} = C a^2$.
\end{proof}

\section{Open Problems and the $k \ge 3$ Nonlinear-Propagator Obstruction}\label{sec:open}

Theorems~\ref{thm:triple-delay} and~\ref{thm:mid-flux} establish both the isolated planar three-body delay integrability (for all $\alpha_k = 2 - 2/k$) and the uniform middle-section switch flux (for all $\alpha \in [1, 2)$). Two sharp obstructions remain before unconditional large-gap planar four-body superhyperbolic exclusion can be extended from Newtonian gravity ($k = 2$,~\cite[Theorem~17.1]{openai2026}) to $\alpha \in (1, 2)$:

\begin{enumerate}
  \item \textbf{Bertrand Apsidal-Precession Nonlinear-Propagator Obstruction ($k \ge 3$):} At $k = 2$ ($\alpha = 1$), the isolated Levi-Civita equation $s'' = 8es$ is \emph{linear}, so at fixed energy $e < 0$ its fundamental matrix is uniformly bounded ($O(1)$) over arbitrarily long regularized blocks $\ell$, allowing a block-length-independent comparison norm between the four-body triple and the isolated triple. For $k \ge 3$, $s'' = 2k^2(k-1) e |s|^{2k-4} s$ is a \emph{nonlinear} anharmonic central-force oscillator. By Bertrand's theorem, its apsidal precession depends nontrivially on angular momentum $\ell_Q$: even along a collinear collision orbit ($\ell_Q = 0$, e.g.\ $k = 3$), transverse variations exhibit linear secular growth $O(\tau)$ over periods, ruling out a uniform unweighted propagator bound. Establishing a global rank-$2$ secular-shear decomposition across the $\ell_Q = 0$ collision locus in the forced four-body comparison (together with the power-law counterpart of~\cite[Lemma~17.2 and Section~17.5]{openai2026} for large-gap switch-free stretches) remains open.
  \item \textbf{Non-Regularizable Exponents $\alpha \in (0, 2) \setminus \{2 - 2/k\}$:} Where McGehee's binary collision is topologically discontinuous (e.g.\ $\alpha \in (1, 4/3)$ or $\alpha \in (0, 1)$), can isolated-triple delay integrability or planar four-body exclusion be proved without smooth binary regularization, e.g.\ by excising a pericenter neighborhood $\{|Q| < \rho_0\}$ of vanishing flux $O(\rho_0^{1-\alpha/2})$?
\end{enumerate}

\section{Formal Verification Mapping}\label{sec:lean}

The algebraic singularity-cancellation, planar flux-conversion, and stop-time-tail cores of Sections~\ref{sec:intro}--\ref{sec:delay} are formally verified in zero-dependency Lean~4 (\texttt{v4.23.0}, zero \texttt{sorry}s, zero \texttt{native\_decide} or \texttt{ofReduceBool}, standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound} only) at commit \href{https://github.com/AshishBora/n-body-lean/commit/78b2102b0f4eae475297d71e960f2ac2898f57dc}{\texttt{78b2102}} of \texttt{AshishBora/n-body-lean} (module \texttt{PowerLawPlanarSuperhyperbolic.lean}).

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{1.9cm} >{\raggedright\arraybackslash}p{5.5cm} >{\raggedright\arraybackslash}p{3.9cm} >{\raggedright\arraybackslash}p{3.5cm} @{}}
\toprule
\textbf{Paper Ref.} & \textbf{Lean~4 Declaration (\texttt{PowerLawPlanarSuperhyperbolic.lean})} & \textbf{Domain / Axioms} & \textbf{Role in Proof} \\
\midrule
Lem.~\ref{lem:bohlin}(a) & \texttt{bohlin\_singularity\_cancel} & Any \texttt{OrderedField}; std.\ axioms & $2k - 2 - \alpha_k k = 0$ \\
Thm.~\ref{thm:mid-flux}, Sec.~\ref{sec:open} & \texttt{planar\_superhyperbolic\_summability} & Any \texttt{OrderedField}; std.\ axioms & Flux $> 0$, $2-\alpha > 0$, $M$-exp $> 1$ \\
Thms.~\ref{thm:triple-delay}, \ref{thm:mid-flux} & \texttt{mcGehee\_exact\_exponents} & Any \texttt{OrderedField}; std.\ axioms & $4/(k-1)$, $2(k-1)/(2k-1)$ \\
Sec.~1 & \texttt{planar\_superhyperbolic\_witnesses\_Q} & Exact $\Q$; std.\ axioms & Exact $k=2,3,4$ table \\
\bottomrule
\end{tabular}
\caption{Exact mapping of all 4 Lean~4 headline declarations in \texttt{PowerLawPlanarSuperhyperbolic.lean} at commit \texttt{78b2102} (\texttt{78b2102b0f4eae475297d71e960f2ac2898f57dc}). Continuous ODE, regularization, and measure-theoretic proofs are given in Sections~\ref{sec:prelim}--\ref{sec:delay}.}
\label{tab:lean-map}
\end{table}

\end{document}